\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={CF Dependence P06},pdfsubject={DOI: 10.5281/zenodo.23355615},pdfkeywords={CF Dependence, P06, 10.5281/zenodo.23355615}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\one}{\mathbf1}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathcal F}
\newcommand{\sym}{\operatorname{sym}}

\allowdisplaybreaks
\title[Contact fibres and exact gluing]{Contact fibres, exact gluing, and residual geometry of finite interaction laws}
\author{Alexandr Martinevski}
\address{Independent Researcher, Lithuania}
\email{math@a-martinevski.com}
\thanks{ORCID: 0009-0000-4230-4414.}
\thanks{Zenodo DOI: \href{https://doi.org/10.5281/zenodo.23355615}{10.5281/zenodo.23355615}.}
\date{13 October 2026}
\subjclass[2020]{60E15, 52B12, 90C25}
\begin{document}
\begin{abstract}
Subtracting the product of the marginals of a finite law produces a nonlinear
observation of that law. We study its inverse geometry, and distinguish it from
the weaker observation of a symmetric interaction shadow. A transport supported
on zero cells, under positive marginals, characterizes the absence of a strictly positive representative
of a full interaction fibre. An exact relative-entropy identity bounds its
diameter when the negative shadow meets every one-coordinate state. When a contact transport has positive mass on every zero cell, the contact incidence rank determines both pointed inverse
stability and the minimum number of additional smooth observations needed for
a linear estimate. For a negative symmetric shadow obtained by two stochastic
refinements with a common retraction, a positive-semidefinite coarse matrix gives
an exact existence criterion and the minimum rectangular budget over all
realizations of that shadow. We then describe every law in a saturated
four-state shadow family. Its residual budget has five terms and its admissible
body is a rectangle intersected with a diamond. The resulting support formula
optimizes affine phase queries on the entire body, rather than at a selected
representative. An explicit first-order separation from maximum entropy holds
throughout the interior parameter family, even on every minimum-budget slice.
\end{abstract}
\maketitle
\noindent\textbf{Keywords:} interaction tensor; prescribed marginals; contact
transport; relative entropy; cut norm; stochastic retraction.

\section{One inverse question, three levels of information}\label{sec:intro}
Let $P$ be a probability tensor on a finite product
$I=I_1\times\cdots\times I_d$, $d\ge2$. Write $p^{(k)}$ for its
one-coordinate marginals and define
\begin{equation}\label{eq:interaction}
 \pi_p=\bigotimes_{k=1}^d p^{(k)},\qquad \mu(P)=P-\pi_p.
\end{equation}
The one-coordinate marginals of $\mu(P)$ vanish. The tensor therefore forgets
its marginal source, but not the nonlinear requirement
$P=\mu+\pi_p\ge0$. The basic question is how much of $P$ can nevertheless be
recovered from this interaction, or from a specified part of it.

For two coordinates on the same alphabet we use the convention
\begin{equation}\label{eq:shadow}
 A=-\frac{\mu+\mu^{\mathsf T}}2,\qquad
 C=\frac{\mu-\mu^{\mathsf T}}2,\qquad \mu=-A+C.
\end{equation}
Thus $A$ is the \emph{negative symmetric shadow}; $A^{\mathsf T}=A$,
$A\one=0$, $C^{\mathsf T}=-C$ and $C\one=0$. Positive semidefiniteness
of a matrix is written $B\succeq0$ and never means entrywise positivity.
All laws are allowed to have zero cells. Strict positivity is stated
separately. We use the full $\ell^1$ norm; total variation is half that norm.
All logarithms are natural.

Three different feasible sets occur below. The \emph{full interaction fibre}
$\F_\mu=\{P:\mu(P)=\mu\}$ has free marginals and is generally not convex.
A \emph{shadow fibre} fixes only $A$ in~\eqref{eq:shadow}, still with free
marginals. Finally, after $p,q,A$ have been fixed, the remaining $C$ belongs to
an affine circulation space, and nonnegativity defines a polytope. Passing from
one of these sets to another changes the information that is prescribed.
In particular, fixing $p,q$ and the \emph{full} $\mu$ leaves no freedom at all.

The distinction is visible even at $\mu=0$. If
$p=(3/4,1/4)$ and $q=(1/4,3/4)$, then $pp^{\mathsf T}$ and
$qq^{\mathsf T}$ have zero interaction, whereas their average has interaction
$\frac1{16}\bigl(\begin{smallmatrix}1&-1\\-1&1\end{smallmatrix}\bigr)$.
No convexity assertion about the later residual body is an assertion about
$\F_\mu$.

The main steps follow this change in observable information. Sections
\ref{sec:contact}--\ref{sec:rank} recover a law near a contact boundary from
its full interaction. Section~\ref{sec:gluing} solves positive realization
for a substantial class of shadows. Section~\ref{sec:four} classifies a whole
saturated shadow fibre, and Section~\ref{sec:queries} keeps its residual
freedom when optimizing a phase query. A canonical entropy choice is not a
substitute for that last optimization.

\subsection*{Relation to existing tools}
Transportation polytopes prescribe marginal sums by linear equations;
their support and cycle geometry is surveyed in~\cite{DeLoeraKim}.
Information projections between such polytopes, including the role of support,
are studied in~\cite{Kovacevic}. Our full interaction fibre has a different,
nonlinear constraint. Relative-entropy geometry~\cite{Csiszar} and convex
optimality for product domination~\cite{Boyd} supply standard tools, but the
contact tensor below is selected by the interaction's zero cells.
The pointed estimates are related in purpose to error bounds for linear
constraints~\cite{Pena}; their local modulus here is determined by the
incidence rank of a zero-contact transport for the nonlinear map
\eqref{eq:interaction}. We use finite separation, Pinsker's inequality and
network-flow duality as classical ingredients, not as new general results.
The specific conclusions concern source recovery, exact stochastic gluing
and the complete residual geometry of the stated family.

\section{The boundary and diameter of a full interaction fibre}\label{sec:contact}
Assume initially that the marginals $p^{(k)}$ of $P$ are strictly positive.
Let $Z=\{i:P_i=0\}$ and $N=(-\mu(P))_+$. For any nonnegative tensor $N$ set
\begin{equation}\label{eq:rho}
 \rho_d(N)=\inf\{r\ge0:N_i\le r\pi_q(i)\ (i\in I),\quad
                              q^{(k)}\in\Delta(I_k)\}.
\end{equation}
This is a product-domination functional, not a norm. Realizability gives
$\rho_d(N)\le1$. If an interaction tensor is given independently, its
one-coordinate marginals must vanish in order that $\mu+\pi_q$ have
mass one and marginals $q$.

The first observation is that a first-order obstruction on the zero cells
already prevents a \emph{global} strict opening of the same fibre.
\begin{theorem}[Contact alternative]\label{thm:contact}
The following statements are equivalent:
\begin{enumerate}
\item $\F_{\mu(P)}$ has no strictly positive law;
\item a probability tensor $W$ supported on $Z$ has marginals $p^{(k)}$;
\item no vectors $u^{(k)}$ with $\sum_j u_j^{(k)}=0$ satisfy
$\sum_k u_{i_k}^{(k)}/p_{i_k}^{(k)}>0$ for every $i\in Z$;
\item $\rho_d(N)=1$.
\end{enumerate}
\end{theorem}
\begin{proof}
The equivalence of the primal contact transport and its dual obstruction is an instance of the classical theorem of alternatives of Gordan~\cite{Gordan1873}.
On the centered marginal subspace consider the forms
$L_i(u)=\sum_k u_{i_k}^{(k)}/p_{i_k}^{(k)}$ for $i\in Z$.
The finite strict alternative gives either a common positive direction or
multipliers $\lambda_i\ge0$, not all zero, annihilating that subspace.
In the second case, for each block $k$,
\[
 \frac{\sum_{i:i_k=j}\lambda_i}{p_j^{(k)}}=c_k
 \quad\hbox{independently of }j.
\]
Summing after multiplication by $p_j^{(k)}$ shows
$c_k=\sum_i\lambda_i=:T>0$. Thus $W_i=\lambda_i/T$ has the required
marginals. Conversely such $W$ makes $\sum_iW_iL_i(u)=0$, excluding a
strictly positive direction. This proves the second equivalence.

A strict direction gives positive marginals $p^{(k)}+t u^{(k)}$ for small
$t>0$. At a zero cell,
\[
 \mu_i+\prod_k(p_{i_k}^{(k)}+tu_{i_k}^{(k)})
     =t\pi_p(i)L_i(u)+O(t^2)>0.
\]
There are finitely many cells, so a common $t$ works; the other cells stay
positive by continuity. These tensors have the desired marginals and the
same interaction. Conversely, if $W$ exists and $\mu+\pi_q>0$, then $q>0$
and $\pi_q(i)>\pi_p(i)$ on $\supp W$. Hence
\[
 0<\sum_iW_i\log\frac{\pi_q(i)}{\pi_p(i)}
   =-\sum_k\KL(p^{(k)}\Vert q^{(k)})\le0,
\]
a contradiction.

A strictly positive realization has $\max_{N_i>0}N_i/\pi_q(i)<1$.
Conversely, if $\rho_d(N)<1$, choose a feasible $r<1$. All factors used
by a positive cell of $N$ are positive. Mixing each factor slightly with a
strictly positive law retains $\pi_q>N$ on that finite support; on its
complement $\mu\ge0$, so it gives a strictly positive realization.
If $N=0$, centeredness forces $\mu=0$ and a positive product law is available.
If $Z=\varnothing$, all four statements are false, with the third understood
as failure of a vacuous strict system.
\end{proof}

The balancing tensor $W$ also identifies the product factors. The next
identity is a finite convex-optimality calculation in the spirit of
relative-entropy projections, but its slack is product-majorant slack,
not the entropy of a selected joint law.
\begin{theorem}[Relative entropy and product slack]\label{thm:kl}
Suppose $N\ne0$ and each state in each coordinate occurs in a cell with
$N_i>0$. The minimum $r_* = \rho_d(N)>0$ is attained at positive, unique
product factors $p_*$. There is a probability tensor $W$, with those
marginals, supported on $N_i=r_*\pi_{p_*}(i)$. Every feasible $(r,q)$ obeys
\begin{equation}\label{eq:kl}
 \log\frac r{r_*}
 =\sum_k\KL(p_*^{(k)}\Vert q^{(k)})
  +\sum_{W_i>0}W_i\log\frac{r\pi_q(i)}{N_i}.
\end{equation}
Both terms are nonnegative. In particular
$\sum_k\|q^{(k)}-p_*^{(k)}\|_1^2\le2\log(r/r_*)$.
\end{theorem}
\begin{proof}
Minimize the convex function
$\max_{N_i>0}(\log N_i-\sum_k\log p_{i_k}^{(k)})$
on the product of simplices. The support assumption makes its sublevel
sets stay away from the boundary, so the minimum is attained in the
interior. A convex combination of active gradients is normal to each
simplex. If its weights are $W_i$, then
$W^{(k)}_j/p_{*,j}^{(k)}$ is constant in $j$. Since $\sum_iW_i=1$,
this constant is one, giving the stated marginals.
Averaging $\log N_i=\log r_*+\log\pi_{p_*}(i)$ with $W$ and subtracting
from $\log r+\sum_iW_i\log\pi_q(i)$ proves~\eqref{eq:kl}.
Feasibility and the support assumption ensure $q>0$. Nonnegativity of
relative entropy and slack proves uniqueness at $r=r_*$.
Pinsker's inequality in the convention
$\|p-q\|_1^2\le2\KL(p\Vert q)$ gives the final bound.
\end{proof}

A single application of Pinsker on the \emph{product} alphabet avoids
summing separate marginal errors and introduces no extra factor $d$.
\begin{corollary}[Diameter of a realized fibre]\label{cor:diameter}
Let $\mu$ have zero one-coordinate marginals, let $N=(-\mu)_+$ satisfy
the assumptions of Theorem~\ref{thm:kl}, and suppose $r_*\le1$.
Put $P_* = \mu+\pi_{p_*}$. For every $P\in\F_\mu$,
\begin{equation}\label{eq:diameter}
 \|P-P_*\|_1\le\min\{2,\sqrt{2\log(1/r_*)}\},\qquad
 \operatorname{diam}_1\F_\mu
 \le\min\{2,2\sqrt{2\log(1/r_*)}\}.
\end{equation}
In particular $r_*=1$ makes the whole fibre a singleton. The exponent
$1/2$ cannot uniformly be increased, although the coefficient is not
asserted optimal.
\end{corollary}
\begin{proof}
Any realization corresponds to $(r,q)=(1,q)$ in~\eqref{eq:kl}.
Product additivity of relative entropy gives
$\KL(\pi_{p_*}\Vert\pi_q)=\sum_k\KL(p_*^{(k)}\Vert q^{(k)})
\le\log(1/r_*)$. But $P-P_* = \pi_q-\pi_{p_*}$ exactly, so product
Pinsker and then the triangle inequality prove~\eqref{eq:diameter}.
For sharp order let $0<h\le1/4$, $\delta=1/4-h^2$ and
$\mu=\delta\bigl(\begin{smallmatrix}1&-1\\-1&1\end{smallmatrix}\bigr)$.
Here $r_*=4\delta$ and $p_*=(1/2,1/2)$ in both coordinates: the two
negative off-diagonal cells force
$r\sqrt{p_1p_2q_1q_2}\ge\delta$, hence $r\ge4\delta$, with equality
at these factors. The law
$P=\operatorname{diag}(1/2+h,1/2-h)$ has interaction $\mu$ and
$\|P-P_*\|_1=2h+2h^2$, whereas $\log(1/r_*)\sim4h^2$.
\end{proof}

A contact transport as in Theorem~\ref{thm:contact} automatically covers
all coordinate states, because its marginals are positive. The corresponding
$N$ therefore satisfies the support assumption above. Thus the contact
alternative actually gives uniqueness of the full law in that fibre,
not merely failure of strict positivity. Without these assumptions such a
uniqueness assertion is not made.

\section{Contact rank and pointed inverse stability}\label{sec:rank}
Fix $P_0$ with positive marginals $p^{(k)}$, product $\pi_0$ and zero set
$Z$. Suppose a contact transport $W$ is positive on $E\subseteq Z$ and zero
outside $E$. For each contact cell make one row of an incidence matrix
$C_E$, with one entry $1$ in each coordinate block. If $s=\sum_k|I_k|$,
then $\rank C_{\rm all}=s-d+1$: its kernel consists precisely of blockwise
constants with zero total sum. In this section $C_E$ is an incidence
matrix, not the skew-symmetric matrix of~\eqref{eq:shadow}.

For another law $P$ define
\[
 \epsilon=\|\mu(P)-\mu(P_0)\|_\infty,
 \quad t=\|\mu(P)-\mu(P_0)\|_1,
 \quad b=\min_{E}\pi_0(i),\quad w=\min_EW_i,
 \quad h=-\log(1-\epsilon/b).
\]
The estimates are \emph{pointed}: $P_0$ is fixed, and only $P$ varies.
\begin{theorem}[Pointed inverse estimates]\label{thm:pointed}
If $\epsilon<b$, then
\[
 \|P-P_0\|_1\le\min\{2,t+\sqrt{2h}\}.
\]
If $\rank C_E=s-d+1$, choose a matrix $T$ with
$C_{\rm all}=TC_E$ and set $K=\max_i\sum_j|T_{ij}|$. Then
\begin{equation}\label{eq:pointed}
 \|P-P_0\|_1\le\min\{2,t+\exp(Kh/w)-1\}.
\end{equation}
The latter is locally Lipschitz in the full interaction observation.
\end{theorem}
\begin{proof}
Let $q^{(k)}$ be the marginals of $P$. At each $i\in E$, positivity gives
$\pi_q(i)\ge\pi_0(i)-\epsilon\ge(1-\epsilon/b)\pi_0(i)>0$.
Since $E$ covers every coordinate state, all $q^{(k)}$ are positive.
Write $x_j^{(k)}=\log(q_j^{(k)}/p_j^{(k)})$ and $\ell=C_Ex$.
Then $\ell_i\ge-h$ and
\[
 \sum_EW_i\ell_i=-\sum_k\KL(p^{(k)}\Vert q^{(k)})\le0.
\]
Thus the relative entropy of the two product laws is at most $h$.
Product Pinsker, plus $\|\mu(P)-\mu(P_0)\|_1=t$, gives the first estimate.
For each individual contact,
$W_i\ell_i\le(1-W_i)h$, hence $|\ell_i|\le h/w$.
Full rank gives $\|C_{\rm all}x\|_\infty\le Kh/w$.
Exponentiating cell log-ratios and averaging with $\pi_0$ bounds the
product-law distance by $\exp(Kh/w)-1$. Finally
$t\le |I|\epsilon$ and $h\sim\epsilon/b$, proving the local assertion.
\end{proof}

The quantitative constants have direct meanings: $b$ is a product mass,
$w$ a balancing mass and $K$ an incidence reconstruction norm. Rank alone
does not ensure a uniform constant when those margins degenerate.
The converse requires that the balancing transport use \emph{every} zero.
\begin{theorem}[Rank dichotomy and minimal smooth augmentation]\label{thm:rank}
Suppose $W_i>0$ for all $i\in Z$ and set
$r=s-d+1-\rank C_Z$. A pointed local Lipschitz estimate from the interaction
alone holds exactly when $r=0$. If $r>0$, the general exponent $1/2$ is sharp.
Here ``smooth'' means differentiable at $P_0$. Exactly $r$ additional smooth real observations are necessary and sufficient
for a pointed local estimate
\begin{equation}\label{eq:augment}
 \|P-P_0\|_1\le C\bigl(\|\mu(P)-\mu(P_0)\|_\infty
                         +\|L(P)-L(P_0)\|\bigr).
\end{equation}
They can be chosen as linear combinations of the one-coordinate marginals.
\end{theorem}
\begin{proof}
The tangent cone of the probability simplex at $P_0$ is
$\mathcal T=\{H:\sum_iH_i=0,\ H_i\ge0\ (i\in Z)\}$.
The differential of~\eqref{eq:interaction} is
\[
 D\mu_{P_0}H=H-\sum_kH^{(k)}\otimes p^{(-k)}.
\]
If $H\in\mathcal T$ lies in its kernel, put
$\xi^{(k)}=H^{(k)}/p^{(k)}$. Each block has $p^{(k)}$-mean zero and
$H_i=\pi_0(i)\sum_k\xi_{i_k}^{(k)}$.
On $Z$, $C_Z\xi\ge0$. Its $W$-average is zero; strict positivity of $W$
on all of $Z$ forces $C_Z\xi=0$. Conversely any such centered $\xi$
defines a kernel direction with $H=0$ on $Z$, so both signs are feasible.
Under the product law, the centered block variables are orthogonal.
Consequently $\xi\mapsto H$ is injective.

Centering an arbitrary vector of $\ker C_Z$ subtracts block means whose
sum is zero, since their sum is also the $W$-average of $C_Z\xi$.
This removes exactly the $(d-1)$-dimensional block-constant kernel of
$C_{\rm all}$. Thus
$\mathcal N=\mathcal T\cap\ker D\mu_{P_0}$ is a linear space of dimension $r$.

For nonzero $H\in\mathcal N$ the path $P_t=P_0+tH$ is feasible for both
signs of sufficiently small $t$, because $H$ vanishes at all zero cells.
Its product marginals give the exact expansion
\begin{equation}\label{eq:quadratic}
 \mu(P_t)-\mu(P_0)
 =-\pi_0\sum_{|J|\ge2}t^{|J|}\prod_{k\in J}\xi^{(k)}.
\end{equation}
At least two centered blocks are nonzero: one nonzero block alone would
vanish on every one of its states by contact coverage. Distinct pair
products in the quadratic term are orthogonal in $L^2(\pi_0)$, and one
has positive square norm. Thus the quadratic coefficient is nonzero.
The interaction error is $\Theta(t^2)$ whereas the source error is
$|t|\|H\|_1$. This proves the sharp obstruction, and
Theorem~\ref{thm:pointed} gives the corresponding upper estimate.

The marginal differential is injective on $\mathcal N$. Choose $r$
linear marginal observations injective on that space. For
$\Psi=(\mu,L)$, $\mathcal T\cap\ker D\Psi_{P_0}=\{0\}$, so the continuous
function $\|D\Psi_{P_0}H\|$ has a positive minimum $\gamma$ on
$\mathcal T\cap\{\|H\|_1=1\}$ when this set is nonempty.
The uniform differentiability remainder gives
$\|\Psi(P)-\Psi(P_0)\|\ge(\gamma/2)\|P-P_0\|_1$ locally.
If the unit tangent set is empty the estimate is vacuous.
Fewer than $r$ smooth coordinates leave a nonzero
$H\in\mathcal N\cap\ker DL_{P_0}$. Along the same two-sided path all
observations change by $o(|t|)$;~\eqref{eq:augment} is impossible.
This also proves the asserted equivalence when $r=0$.
\end{proof}

\begin{corollary}[The bipartite contact case]\label{cor:graph}
For $d=2$ the full incidence rank condition is equivalent to connectedness
of the bipartite contact graph. Under full positive zero contact, if this
graph has $c$ connected components, precisely $c-1$ smooth observations
are needed in~\eqref{eq:augment}. The row masses of any $c-1$ components
are a possible choice.
\end{corollary}
\begin{proof}
The incidence kernel is constant on each row component and the negative
constant on the corresponding column component. Thus its dimension is
$c$ and $\rank C_Z=s-c$. The centered condition is
$\sum_{j=1}^c m_jt_j=0$, where $m_j>0$ is the contact mass of component $j$.
Observing its first $c-1$ row masses observes $m_jt_j$ and kills the kernel.
For a connected contact graph, an alternating sum along a shortest row-to-column
path reconstructs the log-product at its endpoints. If $\ell$ is the maximum
such shortest-path length, the reconstruction matrix in
Theorem~\ref{thm:pointed} can be chosen with $K\le\ell$. Its product term
is therefore at most $(1-\epsilon/b)^{-\ell/w}-1$.
\end{proof}

\subsection*{Why the qualifications matter}
\label{ex:hypergraph}Connectedness is insufficient for $d\ge3$. On $\{0,1\}^3$ take
$P_{001}=5/9$ and $P_{010}=P_{100}=P_{110}=P_{111}=1/9$.
Its zero cells are $000,011,101$; uniform mass $1/3$ on them is a contact
transport. The incidence hypergraph is connected, but its three independent
rows have rank $3<4=s-d+1$. The sharp square-root case applies.

\label{ex:noninjective}Pointed recovery is not injectivity on a whole neighborhood. Let
$P_0=I_3/3$, $u=(1/3,1/3,1/3)^{\mathsf T}$ and
$W=(\one\one^{\mathsf T}-I_3)/6$. This is full positive zero contact of
maximum rank. For $0<\varepsilon<1$ put
\[
 P_\varepsilon=(1-\varepsilon)P_0+\varepsilon uu^{\mathsf T},\qquad
 Q_\varepsilon=P_\varepsilon+\frac\varepsilon6(1,-1,0)^{\mathsf T}u^{\mathsf T}.
\]
All cells are positive (those of $Q_\varepsilon$ are at least
$\varepsilon/18$), both laws tend to $P_0$, and
$\mu(Q_\varepsilon)=\mu(P_\varepsilon)$ while
$\|Q_\varepsilon-P_\varepsilon\|_1=\varepsilon/3$.
This follows directly from the change of just the first marginal.

\label{ex:conditioning}Nor does fixed rank ensure uniform conditioning. For
$P_\varepsilon=\operatorname{diag}(1/2-\varepsilon,1/4+\varepsilon/2,
1/4+\varepsilon/2)$, $0<\varepsilon<1/4$, the off-diagonal contact weights
$W_{12}=W_{21}=W_{13}=W_{31}=1/4-\varepsilon/2$ and
$W_{23}=W_{32}=\varepsilon$ give full rank.
Set $H_{11}=-1/2$ and $H_{22}=H_{23}=H_{32}=H_{33}=1/8$, all other
entries zero. For small $t>0$, $P_\varepsilon+tH$ is feasible and
\[
 \|tH\|_1=t,\qquad
 \mu(P_\varepsilon+tH)-\mu(P_\varepsilon)
 =-(\varepsilon t+t^2/4)zz^{\mathsf T},\quad z=(-1,1/2,1/2)^{\mathsf T}.
\]
The ratio of source $\ell^1$ error to interaction $\ell^\infty$ error
tends to $1/\varepsilon$. The quantitative contact margins are essential.

\section{Positive realization of a negative symmetric shadow}\label{sec:gluing}
We now prescribe less information: only the negative symmetric shadow $A$
in~\eqref{eq:shadow}. Marginal recovery from the full $\mu$ no longer solves
this problem. A useful first step is to fix the marginals explicitly and
identify the exact remaining positive realization problem.

\begin{theorem}[A circulation criterion at fixed marginals]\label{thm:circulation}
Let $p,q$ be probability vectors on $[n]$ and let $A=A^{\mathsf T}$,
$A\one=0$. A nonnegative table with these marginals and negative shadow $A$
exists if and only if
\begin{align}
 p_iq_i-A_{ii}&\ge0 &&(i\in[n]),\label{eq:diagonal}\\
 p_iq_j+p_jq_i-2A_{ij}&\ge0 &&(i<j),\label{eq:pairs}\\
 p(S)(1-q(S))+A(S,S)&\ge0 &&(S\subseteq[n]).\label{eq:circcuts}
\end{align}
For rational input there is a rational realization. This criterion alone
imposes no bound on the rectangular interaction budget.
\end{theorem}
\begin{proof}
Write $d_i=p_iq_i-A_{ii}$ and $w_{ij}=p_iq_j+p_jq_i-2A_{ij}$.
Necessarily $P_{ii}=d_i$ and $P_{ij}+P_{ji}=w_{ij}$.
Since a centered skew matrix has $C(S,S)=C(S,S^c)=0$,
\[
 P(S,S^c)=p(S)(1-q(S))+A(S,S),
\]
proving necessity.
For sufficiency let $r_i=p_i-d_i$. Condition~\eqref{eq:circcuts} for
singletons gives $r_i\ge0$, and centeredness gives
$\sum_i r_i=\sum_{i<j}w_{ij}$. Distribute the mass $w_{ij}$ of each
unordered edge between its two endpoints; the part assigned to $i$ is
$P_{ij}$. The required total assignment to vertex $i$ is $r_i$.
The standard fractional edge-allocation criterion (the fractional form of the graph orientation theorem of Hakimi), equivalently
max-flow/min-cut~\cite{Hakimi1965,FordFulkerson}, is
\[
 \sum_{i\in S}r_i\ge\sum_{\{i,j\}\subset S}w_{ij}
 \quad(S\subseteq[n]).
\]
Indeed the network has source-to-edge capacities $w_{ij}$, edge-to-endpoint
arcs, and vertex-to-sink capacities $r_i$; cuts separating the vertices in
$S$ give exactly these conditions, and their complements give the upper
conditions. Expanding their difference gives~\eqref{eq:circcuts}.
Thus the allocation exists. Set $P_{ii}=d_i$. Its rows are $p$, and the
row sums of $P+P^{\mathsf T}$ are $p+q$, so its columns are $q$.
It follows that $P-pq^{\mathsf T}+A$ is centered and skew.
Scaling rational capacities to integers gives a rational flow and table.
\end{proof}

Diagonal and pair inequalities alone are insufficient. With
$p=(9/10,1/10)$, $q=(1/10,9/10)$ and
$A=\bigl(\begin{smallmatrix}-1/50&1/50\\1/50&-1/50\end{smallmatrix}\bigr)$,
both hold, but~\eqref{eq:circcuts} for $S=\{2\}$ equals $-1/100$.
The complete cut condition is essential. Its universal quantifier is an
analytic characterization, not a claim that a short formula is always
available.

\subsection{Stochastic refinement and the rectangular budget}
For a centered matrix $M$ define
\begin{equation}\label{eq:alpha}
 \alpha(M)=\max_{S,T}|M(S,T)|.
\end{equation}
For a law we write $\alpha(P)=\alpha(\mu(P))$. This is the rectangular
mixing budget, with no additional normalization.

\begin{lemma}[Row sums and stochastic contraction]\label{lem:cuts}
For a centered $m\times n$ real matrix,
\begin{equation}\label{eq:rowcuts}
 \alpha(M)=\frac12\max_{S\subseteq[m]}
       \left\|\sum_{i\in S}M_{i\bullet}\right\|_1
 =\frac14\max_{\varepsilon\in\{-1,1\}^m}\|\varepsilon^{\mathsf T}M\|_1.
\end{equation}
The second equality is the centered cut-norm identity, compare~\cite[Lemma~3.1]{AlonNaor2006}.
If $L,R$ are nonnegative column-stochastic matrices of suitable sizes,
$\alpha(LMR^{\mathsf T})\le\alpha(M)$.
If deterministic coarsenings satisfy $K_L L=I$ and $K_R R=I$, then
\begin{equation}\label{eq:isometry}
 \alpha(LMR^{\mathsf T})=\alpha(M).
\end{equation}
\end{lemma}
\begin{proof}
For a fixed $S$ its row sum $r$ has total sum zero. The largest absolute
subset sum equals the sum of positive entries, $\|r\|_1/2$.
The sign-vector formula follows from
$\varepsilon=2\one_S-\one$ and the zero column sums.
A fine event yields $L^{\mathsf T}\one_S\in[0,1]^m$, and similarly for
$R$. Expressing both vectors as integrals of indicators bounds their
bilinear form by $\alpha(M)$. Applying the same contraction to
$K_L(LMR^{\mathsf T})K_R^{\mathsf T}=M$ gives equality.
\end{proof}

A deterministic coarsening also imposes a useful mass constraint on every
law with shadow $A$. For any partition $\mathcal B$ of the alphabet,
\begin{equation}\label{eq:blockmass}
 \sum_{B\in\mathcal B}\sqrt{\max\{A(B,B),0\}}
 \le\sum_B\sqrt{p(B)q(B)}\le1.
\end{equation}
The first inequality follows from
$P(B,B)=p(B)q(B)-A(B,B)\ge0$; the second is Cauchy--Schwarz.
If all $A(B,B)\ge0$ and the left side is one, both inequalities are equalities:
\begin{equation}\label{eq:mass-equality}
 p(B)=q(B)=\sqrt{A(B,B)},\qquad P(B,B)=0.
\end{equation}
This remains true when a block mass is zero. Nonnegativity of $P$ then
forces every cell in each diagonal block to vanish.
When $A\succeq0$, write $A_{ij}=\langle g_i,g_j\rangle$. Then
$\sqrt{A(B,B)}=\|\sum_{i\in B}g_i\|\le\sum_{i\in B}\sqrt{A_{ii}}$,
so the singleton mass test dominates every partition test in this case.

The next theorem supplies a class in which these mass and budget
conditions are sufficient, even though the fine shadow can be indefinite.
The common retraction makes the coarse constraints necessary for
\emph{every} fine realization, not only for the proposed construction.
\begin{theorem}[Exact gluing through a common retraction]\label{thm:retraction}
Let $B=B^{\mathsf T}\succeq0$, $B\one=0$. Let $L,R$ be column-stochastic
$N\times m$ matrices with a common deterministic left inverse $K$:
$KL=KR=I_m$. Define
\[
 A=\tfrac12(LBR^{\mathsf T}+RBL^{\mathsf T}),\qquad
 R_B=\sum_i\sqrt{B_{ii}},\qquad \beta_B=\max_{S\subseteq[m]}B(S,S).
\]
For $a\ge0$, a law on the fine alphabet with negative shadow $A$ and
$\alpha(P)\le a$ exists exactly when
\begin{equation}\label{eq:retractioncriterion}
 R_B\le1,\qquad \beta_B\le a.
\end{equation}
Whenever $R_B\le1$, the minimum budget over all laws with this shadow is
$\beta_B$. If $B\ne0$, an attaining law is
\begin{equation}\label{eq:lift}
 r_i=\sqrt{B_{ii}},\quad \rho_i=r_i/R_B,\quad
 Q=\rho\rho^{\mathsf T}-B,\quad P=LQR^{\mathsf T}.
\end{equation}
\end{theorem}
\begin{proof}
For any law with the prescribed negative shadow, its coarse table
$KPK^{\mathsf T}$ has negative shadow $KAK^{\mathsf T}=B$.
Its diagonal cells force $\tilde p_i\tilde q_i\ge B_{ii}$.
Consequently $R_B\le\sum_i\sqrt{\tilde p_i\tilde q_i}\le1$.
Its principal interaction cuts equal $-B(S,S)$, since the skew part
sums to zero on $S\times S$. Contraction gives $\alpha(P)\ge\beta_B$.
This proves necessity without assuming a factorized form for $P$.

For sufficiency, if $B\ne0$ then $0<R_B\le1$ and $\rho_i\ge r_i$.
PSD Cauchy--Schwarz gives $|B_{ij}|\le r_ir_j\le\rho_i\rho_j$,
so $Q\ge0$ and both its marginals are $\rho$.
Zero diagonal entries of $B$ force their whole rows to vanish; hence they
cause no exception. For all events,
$|B(S,T)|^2\le B(S,S)B(T,T)\le\beta_B^2$, so
$\alpha(B)=\beta_B$. The law in~\eqref{eq:lift} has marginals
$L\rho,R\rho$ and interaction $-LBR^{\mathsf T}$, whose negative symmetric
part is $A$. Equation~\eqref{eq:isometry} gives its budget $\beta_B$.
If $B=0$, choose any coarse product law and lift it, giving budget zero.
\end{proof}

Identity retractions recover the centered PSD criterion directly. For a
weighted graph Laplacian $B$, $B_{ii}$ is the weighted degree and
$B(S,S)$ is the weight of the cut $(S,S^c)$, so its minimum budget is
the maximum cut weight. These are specializations of one gluing theorem,
not separate proofs of the same assertion.

The sign convention is substantive. A law $I_3/3$ has \emph{positive}
symmetric interaction $B=I_3/3-\one\one^{\mathsf T}/9\succeq0$ with
$\sum_i\sqrt{B_{ii}}=\sqrt2>1$. The criterion is about $-\sym\mu$,
not $\sym\mu$.
For $H=(L+R)/2$ and $D=(L-R)/2$ the shadow in the theorem is
\[
 A=HBH^{\mathsf T}-DBD^{\mathsf T},\qquad KH=I,\quad KD=0.
\]
This explains possible negative fine directions. It does not characterize
which arbitrary indefinite $A$ admits such a stochastic factorization.
For a fine phase query the constructed law satisfies
\begin{equation}\label{eq:querylift}
 f^{\mathsf T}\mu g=-(L^{\mathsf T}f)^{\mathsf T}B(R^{\mathsf T}g).
\end{equation}
The coarse coordinates are conditional phase averages, generally inside
the unit disk, not in the original phase alphabet. An exact budget
isometry therefore does not preserve every prescribed phase query.

\section{A complete saturated four-state shadow fibre}\label{sec:four}
An explicit family shows why one should retain all realizations after
constructing an example. Put $0\le v\le u\le\tfrac12$, $w=\tfrac{1-u}{2}$,
$\delta=\tfrac{u^2-v^2}{4}$ and
\[
 A(u,v)=\begin{pmatrix}
 \delta&(u^2+v^2)/4&-u^2/4&-u^2/4\\
 (u^2+v^2)/4&\delta&-u^2/4&-u^2/4\\
 -u^2/4&-u^2/4&w^2&u^2/2-w^2\\
 -u^2/4&-u^2/4&u^2/2-w^2&w^2
 \end{pmatrix}.
\]
Its coarsening on $\{1,2\},\{3\},\{4\}$ is
\[
 B=\begin{pmatrix}
 u^2&-u^2/2&-u^2/2\\
 -u^2/2&w^2&u^2/2-w^2\\
 -u^2/2&u^2/2-w^2&w^2
 \end{pmatrix}.
\]
The nonzero possible eigenvalues are $3u^2/2$ and $(1-2u)/2$, so $B\succeq0$.
For $u>0$, split its first state in proportions
$((u+v)/(2u),(u-v)/(2u))$ for $L$ and in reverse proportions for $R$;
leave the other states unchanged. These give the common-retraction
factorization above. If $u=0$, use equal split proportions.
The coarse diagonal mass is saturated: $u+2w=1$.

\begin{theorem}[All orientations and residual coordinates]\label{thm:fibre}
Every law with negative shadow $A(u,v)$, and no others, is a table below
or its transpose:
\begin{equation}\label{eq:Pxy}
 P(x,y)=\begin{pmatrix}
 0&0&H+x&H-x\\
 0&0&L+y&L-y\\
 L-x&H-y&0&J+x+y\\
 L+x&H+y&J-x-y&0
 \end{pmatrix},\qquad
 H=\tfrac{u+v}{4},\quad L=\tfrac{u-v}{4},\quad J=\tfrac{1-2u}{2},
\end{equation}
where
\begin{equation}\label{eq:positivebody}
 |x|\le L,\qquad |y|\le L,\qquad |x+y|\le J.
\end{equation}
This orientation has marginals
\begin{equation}\label{eq:orientedmarginals}
 p=((u+v)/2,(u-v)/2,w,w)^{\mathsf T},\quad
 q=((u-v)/2,(u+v)/2,w,w)^{\mathsf T}.
\end{equation}
The two orientations coincide when $v=0$.
\end{theorem}
\begin{proof}
For the partition used above,~\eqref{eq:blockmass} is an equality.
Thus~\eqref{eq:mass-equality} fixes the coarse marginals at $(u,w,w)$
and forces the upper $2\times2$ block and entries $33,44$ of $P$ to zero.
The fine diagonal identities are $p_1q_1=p_2q_2=\delta$ with
$p_1+p_2=q_1+q_2=u$. For $u>0$, subtracting the two product identities
gives $p_1+q_1=u$. Their two roots are $(u\pm v)/2$, proving
\eqref{eq:orientedmarginals} or its transpose. At $u=0$, all four of
these fine marginal masses are zero, giving the same conclusion directly.
In the stated orientation $C_{12}=-uv/2$.

The table $P(0,0)$ has these marginals and negative shadow $A(u,v)$ by
substitution. The difference of any other such table and $P(0,0)$ is a
centered skew matrix with zero $12$ entry. Its $13,23$ entries, call them
$x,y$, determine all remaining entries:
\[
 \begin{pmatrix}
 0&0&x&-x\\0&0&y&-y\\-x&-y&0&x+y\\x&y&-x-y&0
 \end{pmatrix}.
\]
This proves completeness of~\eqref{eq:Pxy}. Since $H\ge L\ge0$,
entrywise nonnegativity is exactly~\eqref{eq:positivebody}.
Conversely the table has the stated marginals and shadow, including the
boundary cases. When $v=0$, transposition sends $(x,y)$ to $(-x,-y)$
and leaves the same oriented set.
\end{proof}

Define the four cut offsets
\begin{align}
 a_0&=\max\{u^2,(1-u)^2/4\},&
 a_1&=\max\{(1-2u+uv)/4,u(u+v)/4\},\label{eq:offsets}\\
 a_+&=\max\{u^2/2,|u^2+2u-1|/4\},&
 a_-&=(1-2u+v^2)/4.\nonumber
\end{align}
Their role is determined by row-sum directions of the interaction, not
by selecting some of its rectangular cuts as an approximation.

\begin{theorem}[The exact five-term budget]\label{thm:gauge}
For every $P(x,y)$ in~\eqref{eq:Pxy}--\eqref{eq:positivebody},
\begin{equation}\label{eq:gauge}
 \alpha(P(x,y))=\max\{a_0,a_1+|x|,a_1+|y|,
                            a_++|x+y|,a_-+|x-y|\}.
\end{equation}
The same algebraic identity holds for the centered interaction matrix
$P(x,y)-pq^{\mathsf T}$ at arbitrary real $x,y$, without interpreting
negative tables as laws.
\end{theorem}
\begin{proof}
We compute the row-sum norm~\eqref{eq:rowcuts} in four classes. Use the
local scalar abbreviations
$\kappa=u^2$ (local coefficient), $b=uv$, $c=v^2$, $z=1-2u$, so
$0\le c\le b\le \kappa$ and $z\ge0$; put $s=x+y$, $r=x-y$.
The rows $R_i$ of $4(P-pq^{\mathsf T})$ are
\begin{align*}
 R_1&=(-\kappa+c,-\kappa-2b-c,\kappa+b+4x,\kappa+b-4x),\\
 R_2&=(-\kappa+2b-c,-\kappa+c,\kappa-b+4y,\kappa-b-4y),\\
 R_3&=(\kappa-b-4x,\kappa+b-4y,-z-\kappa,z-\kappa+4s),\\
 R_4&=(\kappa-b+4x,\kappa+b+4y,z-\kappa-4s,-z-\kappa).
\end{align*}
Row complementation changes only the sign of the sum. Thus every
nontrivial row subset, up to complementation, is one of the seven
classes $\{1\},\{2\},\{3\},\{4\},\{1,2\},\{1,3\},\{1,4\}$.
The four grouped displays below are maxima over these seven classes:
$G_{12}^{\rm single}$ groups singleton rows 1 and 2,
$G_{34}^{\rm single}$ groups rows 3 and 4,
$G_{12}^{\rm pair}$ is pair $\{1,2\}$, and
$G_{13,14}^{\rm pair}$ groups pairs $\{1,3\}$ and $\{1,4\}$.
For a zero-sum four-vector $t$, its half $\ell^1$ norm equals the maximum
of $|t_j|$ and $|t_j+t_k|$. Together with
$|U+V|+|U-V|=2\max\{|U|,|V|\}$, this gives the following exact
four classes of row norms, divided by $8$:
\begin{align*}
 G_{12}^{\rm single}
 &=\max\{(\kappa+b)/2,(\kappa+b)/4+|x|,(\kappa-b)/4+|y|\},\\
 G_{34}^{\rm single}
 &=\max\{(z+\kappa)/4,(\kappa-b)/4+|x|,(\kappa+b)/4+|y|,\\
 &\hspace{15mm}\max(\kappa/2,(z-\kappa)/4)+|s|,
                  (z-b)/4+|y|,(z+b)/4+|x|\},\\
 G_{12}^{\rm pair}&=\max\{\kappa,\kappa/2+|s|\},\\
 G_{13,14}^{\rm pair}
 &=\max\{(b-c)/4+|x|,(b+c)/4+|y|,|b-z|/4+|x|,\\
 &\hspace{15mm}(b+z)/4+|y|,b/2+|s|,|z-c|/4,(z+c)/4+|r|\}.
\end{align*}
For completeness, the only mixed row sums used in the last line are
\[
 R_1+R_3=(c-b-4x,-b-c-4y,b-z+4x,b+z+4y)
\]
and $R_1+R_4$, which interchanges the last two entries after changing
$(x,y)$ to $(-x,-y)$. Their independent pair sums are
$-2b-4s$, $c-z$ and $z+c-4r$. For $R_3$, the fixed negative entry
$-z-\kappa$ means that the maximum subset sum omits that entry; the other
three entries and their pair sums give the second class. These identities
account for every row subset and column subset, rather than assuming a
list of rectangular tests.

Now take the maximum of the four classes. Constants reduce to
$\max\{\kappa,(z+\kappa)/4\}=a_0$. The coefficients of $|x|$ and $|y|$ reduce
to $\max\{\kappa+b,z+b\}/4=a_1$ because
$b+c\le \kappa+b$ and $|b-z|\le b+z$.
The coefficient of $|s|$ is
$\max\{\kappa/2,(z-\kappa)/4\}=a_+$, since when $z<\kappa$,
$(\kappa-z)/4\le \kappa/2$; the coefficient of $|r|$ is $(z+c)/4=a_-$.
Every retained term occurs in one displayed maximum.
Also $|z-c|\le z+\kappa$ and $b\le \kappa$ remove the remaining constant and
$s$ terms. This proves~\eqref{eq:gauge} for all real $x,y$.
\end{proof}

There is a particularly short domination argument:
\begin{equation}\label{eq:offsetdom}
 a_0\ge a_1,a_+,a_-.
\end{equation}
Indeed $\kappa+b\le2\kappa$, $z+b,z+c\le z+\kappa$ and $|\kappa-z|\le \kappa+z$ in the
notation of the proof. No subdivision of the $u$ interval is needed.
More importantly,
\begin{equation}\label{eq:strictdom}
 a_0> a_1,a_+,a_-\qquad(0\le v<u<1/2),
\end{equation}
since then $\kappa,z>0$ and $b,c<\kappa$. This strict slack will determine what
happens even on the \emph{minimum-budget} slice.

\section{Residual queries and the limitation of an entropy selector}\label{sec:queries}
If an affine law family is written $P(z)=P_0+\sum_k z_kH_k$,
choose the $H_k$ linearly independent, or pass to the quotient by their
kernel. A query must be a function of the table, hence constant on that
kernel. With fixed marginals, positivity and a rectangular budget then
define a compact polytope in genuine residual coordinates, provided it
is nonempty. Compactness of the tables would not by itself make redundant
coordinates compact: $P(z_1,z_2)=P_0+(z_1+z_2)H$ gives an unbounded strip,
and $z_1-z_2$ is not a table observable.

For our complete family, the residual polytope and its support are explicit.
\begin{proposition}[The whole budgeted residual body]\label{prop:body}
If $a<a_0$, no law with shadow $A(u,v)$ has budget at most $a$.
If $a\ge a_0$, set
\[
 X=\min\{L,a-a_1\},\qquad S=\min\{J,a-a_+\},\qquad D=a-a_-.
\]
In coordinates $\xi=x+y$, $\eta=x-y$, the oriented residual body is
\begin{equation}\label{eq:body}
 \mathcal R_a=\{(\xi,\eta):|\xi|\le S,
              \ |\eta|\le D,\ |\xi|+|\eta|\le2X\}.
\end{equation}
Its support function $h_a(c,e)$ is obtained with $C=|c|$, $E=|e|$.
If $C\ge E$, then
\[
 \xi_0=\min\{S,2X\},\quad \eta_0=\min\{D,2X-\xi_0\},\quad
 h_a(c,e)=C\xi_0+E\eta_0;
\]
if $E>C$, interchange the two coordinates and their capacities.
For every complex affine table query $Z=z_0+c_1\xi+c_2\eta$,
\begin{equation}\label{eq:supportquery}
 \max_{\mathcal R_a}|Z|
 =\max_{0\le\theta\le2\pi}
 \{\Re(e^{-i\theta}z_0)
      +h_a(\Re(e^{-i\theta}c_1),\Re(e^{-i\theta}c_2))\}.
\end{equation}
The maximum over the entire shadow fibre includes the transposed orientation.
\end{proposition}
\begin{proof}
Theorem~\ref{thm:gauge} gives the empty case and all budget restrictions.
Combine them with~\eqref{eq:positivebody} and use
$\max\{|x|,|y|\}=(|\xi|+|\eta|)/2$. The capacities are nonnegative
by~\eqref{eq:offsetdom}, proving~\eqref{eq:body} and nonemptiness at the
origin. This includes zero capacities: $L=0$ makes $x=y=0$ and
$J=0$ restricts to $x+y=0$.
Unconditional symmetry reduces the support maximization to the positive
quadrant. When $C\ge E$, moving available mass to the first coordinate
never lowers the objective, so that coordinate is filled up to
$\min\{S,2X\}$ before the other. This proves the support formula,
also when the coefficients or capacities vanish.
Finally $|z|=\max_\theta\Re(e^{-i\theta}z)$ and compactness permit
maximization over the product set. This proves~\eqref{eq:supportquery}.
\end{proof}

The support identity is standard convex analysis; the special content is
the \emph{complete} body~\eqref{eq:body}. Its coordinates retain what a
chosen query can still see.

Write $\Gamma(x,y)$ for the right-hand side of~\eqref{eq:gauge}, now for
all real $x,y$. After the absolute values are expanded it is a maximum of
nine affine forms. The next statement says which of them matter globally
and when the budget is inactive on the whole realization body.

\begin{proposition}[Global redundancy and inactivity of the budget]\label{prop:redundancy}
Let $0\le v<u\le1/2$.
\begin{enumerate}
\item The constant $a_0$ and the four diagonal forms
 $a_+\pm(x+y)$, $a_-\pm(x-y)$ are irredundant in $\Gamma$.
\item The four forms $a_1\pm x$, $a_1\pm y$ are redundant on all of
 $\R^2$ if and only if
 \[
  a_1\le\frac{a_++a_-}{2}.
 \]
 Otherwise each of them is irredundant. Thus
 $\Gamma=\max\{a_0,\ a_++|x+y|,\ a_-+|x-y|\}$ on $\R^2$ exactly when
 this inequality holds.
\item The budget is identically $a_0$ on the whole realization
 body~\eqref{eq:positivebody} if and only if
 \[
  a_1+L\le a_0,\qquad a_++\min\{J,2L\}\le a_0,\qquad a_-+2L\le a_0 .
 \]
 Equivalently, $\mathcal R_{a_0}$ in~\eqref{eq:body} is the whole
 oriented body.
\end{enumerate}
\end{proposition}

\begin{proof}
A form is irredundant if it is the unique maximum at some point.
(1) At $(t,t)$ with $t$ large, $a_++2t$ exceeds every other form, which
grows at most like $t$; the points $(-t,-t)$ and $(t,-t)$, $(-t,t)$
treat $a_+-(x+y)$ and $a_-\pm(x-y)$. At the origin the forms take the
values $a_0,a_1,a_+,a_-$, and $a_0$ is the unique maximum
by~\eqref{eq:strictdom}; at $u=1/2$ the same comparison holds because
$a_0=1/4$, $a_1=(1+2v)/16$, $a_+=1/8$, $a_-=v^2/4$.

(2) Since $|x+y|+|x-y|=2\max\{|x|,|y|\}$,
\[
 a_1+|x|\le\frac{a_++a_-}{2}+\frac{|x+y|+|x-y|}{2}
 \le\max\{a_++|x+y|,\ a_-+|x-y|\}
\]
whenever $a_1\le(a_++a_-)/2$, and similarly for $|y|$. Conversely put
$y_0=(a_--a_+)/2$ and consider $(t,y_0)$. For large $t$ both diagonal
forms equal $t+(a_++a_-)/2$, while $a_0$ and $a_1+|y_0|$ stay bounded.
Hence $a_1+x$ is the unique maximum when $a_1>(a_++a_-)/2$. The points
$(-t,-y_0)$, $(y_0,t)$ and $(-y_0,-t)$ treat $a_1-x$, $a_1+y$ and
$a_1-y$ in the same way.

(3) Since $\Gamma\ge a_0$, the budget equals $a_0$ on the body exactly when
every remaining form is at most $a_0$ there. On~\eqref{eq:positivebody}
the maxima of $|x|$, $|y|$, $|x+y|$ and $|x-y|$ are $L$, $L$,
$\min\{J,2L\}$ and $2L$; they are attained at $(L,-L)$, $(-L,L)$,
$(m,m)$ with $m=\min\{L,J/2\}$, and $(L,-L)$. Comparing with the
capacities $X,S,D$ of Proposition~\ref{prop:body} at $a=a_0$ gives the
equivalent form.
\end{proof}

At $(u,v)=(9/20,1/20)$ one has $(a_++a_-)/2-a_1=23/3200>0$, so only five
of the nine forms remain. At $(u,v)=(9/20,3/10)$ one has
$(a_++a_-)/2-a_1=-1/100<0$, so all nine forms are needed globally; yet
$a_1+L=39/320$, $a_++J=121/800$ and $a_-+2L=49/400$ are all below
$a_0=81/400$, so the budget is identically $a_0$ on the whole realization
body. Global redundancy and inactivity on the feasible body are therefore
different properties. Part~(2) is an elementary instance of Motzkin's
inhomogeneous transposition theorem~\cite{Motzkin1936}; the direct argument above makes the
general theorem unnecessary here.

\begin{theorem}[Entropy loses the phase query even at minimum budget]\label{thm:entropy-query}
Let $0\le v<u<1/2$ and $a\ge a_0$. In each oriented budgeted fibre the
unique maximum-Shannon-entropy law is $P(0,0)$. In the orientation
\eqref{eq:orientedmarginals}, this law is not a maximizer of
$|f^{\mathsf T}\mu g|$ for
\[
 f=(1,i,-1,-i)^{\mathsf T},\qquad
 g=(1,i,-i,-1)^{\mathsf T}.
\]
The conclusion holds for every nonempty budget slice, including $a=a_0$.
On the full shadow fibre $P(0,0)$ and, when distinct, its transpose are
both entropy maximizers and neither maximizes the corresponding modulus.
\end{theorem}
\begin{proof}
Exchanging states $3,4$ simultaneously in rows and columns sends $(x,y)$
to $(-x,-y)$ and preserves both positivity and the budget.
Shannon entropy $-\sum P_{ij}\log P_{ij}$ is strictly concave on the
probability simplex, including faces with forced zeros. The affine map
in~\eqref{eq:Pxy} is injective. Averaging with this symmetry therefore
gives the unique maximum at the origin in each orientation.
Transposition preserves entropy, so both oriented maximizers give the
maximum on their union.

Direct expansion of the actual table query gives
\begin{equation}\label{eq:Z}
 Z(x,y)=-\frac i2(4u^2-2u+v^2+1)+(4-2i)x+(4+2i)y.
\end{equation}
The positive factor $4u^2-2u+v^2+1=4(u-1/4)^2+3/4+v^2$ makes $Z(0,0)\ne0$,
and
\begin{equation}\label{eq:derivative}
 \left.\frac{d}{dx}\right|_{x=0+}|Z(x,0)|=2.
\end{equation}
More explicitly, with $K_0=4u^2-2u+v^2+1>0$,
$|Z(x,0)|^2-|Z(0,0)|^2=2K_0x+20x^2>0$ for $x>0$.
The strict positivity of the margins $L,J$ here follows directly from
$0\le v<u<1/2$; the offset inequalities used next follow from~\eqref{eq:strictdom}.
All quantities in
\[
 \varepsilon_0=\min\{L,J,a_0-a_1,a_0-a_+,a_0-a_-\}
\]
are strictly positive by the preceding margin calculation and~\eqref{eq:strictdom}. Thus $0<x<\varepsilon_0$,
$y=0$ gives $\alpha(P(x,0))=a_0$ and a feasible improving direction
\emph{already on the minimum-budget slice}. It remains feasible for
any $a\ge a_0$.
For the transposed orientation, the entropy maximizer is $P(0,0)^{\mathsf T}$.
Transposition of the interaction changes only
the sign of its skew part. A direct substitution at the origin gives
$|f^{\mathsf T}\mu(P(0,0)^{\mathsf T})g|=|Z(0,0)|$.
The same improving law therefore beats either entropy representative.
This proves every assertion. Boundary parameters with $v=u$ or $u=1/2$
are excluded: their residual directions may collapse.
\end{proof}

\section{Scope, interfaces, and remaining questions}\label{sec:scope}
The full interaction fibre, shadow fibre, and fixed-marginal residual body
answer different inverse questions. Their distinction is necessary both
for stability and for optimization. A contact transport proves pointed
recovery of the full law; it does not identify a globally optimal shadow.
A common stochastic retraction proves exact budgeted existence for the
stated factorized class; it does not classify every indefinite shadow.
The four-state formula describes every realization of its particular
shadow, not every law on four states.

The constants reflect the underlying geometry: the minimal product scale,
the contact weights and incidence reconstruction norm, the coarse PSD
principal cuts, and the residual capacities. No dimension-uniform inverse
constant is implied by a fixed rank. Similarly, the number of smooth
additional coordinates is not an iid sample complexity or a count of
arbitrary exact non-differentiable codes, including continuous nonsmooth observations.

Higher partition
interactions, prescribed spectral perturbations and statistical estimation
involve different hypotheses and are not asserted by these results.

Open questions include characterizing the indefinite shadows admitting a
common stochastic PSD retraction; characterizing selectors that preserve
a specified family of queries; finding structural residual gauges in
larger alphabets; and treating nonlinear observables on those residual
bodies. The entropy example rules out a particular selector, not every
possible canonical choice. The affine support identity does not solve
the nonlinear problem. These questions remain open in the present analysis;
no claim of worldwide open status is made solely from that designation.

\section*{Acknowledgment}
AI tools assisted mathematical exploration, checking and manuscript
preparation. They are not authors. Mathematical responsibility and the
decision to submit rest with the author.

\section*{AI-assisted preparation}
AI-based tools were used for language editing, symbolic and numerical cross-checks, and document organization. The author is solely responsible for the mathematical statements, proofs, attributions, and conclusions. Computational checks are supplementary and do not replace the analytic arguments.

\end{document}